\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Best constants for products of normalized remainders of the exponential function}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\NN}{\mathbb N_0}
\newcommand{\RR}{\mathbb R}
\newcommand{\file}[1]{\texttt{#1}}

\title[Products of normalized remainders]{Best constants for products of normalized remainders of the exponential function}
\author{Dylan Ireland}
\date{January 2027}

\begin{document}

\begin{abstract}
For nonnegative integers $m$ and $n$ let $S_{m,n}(u)$ be the sum of $u^j/(j!\binom{j+m+n}{n})$ over $j\ge0$. For
$n\ge1$ this is the derivative of order $m$ of the normalized Taylor remainder of $e^u$ of order $n-1$. He and Qi asked
which differences of products of two such functions are absolutely monotonic on the whole real line, that is, have only
nonnegative derivatives there. We answer their Problem 3. Two families of differences always have this property. In the
other two families a constant is to be chosen, and we find the best one. For $s_1>t_1\ge t_2>s_2\ge0$ with
$s_1+s_2=t_1+t_2$ the function $S_{m,t_1}S_{m,t_2}-A\,S_{m,s_1}S_{m,s_2}$ is absolutely monotonic on the real line if
and only if $A\le t_1!\,t_2!/(s_1!\,s_2!)$, and $S_{m,s_1}S_{m,s_2}-B\,S_{m,t_1}S_{m,t_2}$ is so if and only if
$B\le s_1s_2/(t_1t_2)$. In particular no positive $B$ is possible if $s_2=0$. Both constants do not depend on $m$, and
they are already necessary for the sign of the function itself. This also proves three guesses of Qi and of He and Qi.
Parts of these statements were known in the language of Kummer's confluent hypergeometric function, mostly on the
positive half-line; we say which ones.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The functions}
Let $\NN=\{0,1,2,\dots\}$. If we cut the exponential series after the term of order $n$ and divide the rest by its first
term, we get the \emph{normalized remainder}
\[
T_n(u)=\frac{(n+1)!}{u^{n+1}}\Bigl(e^u-\sum_{i=0}^n\frac{u^i}{i!}\Bigr)=\sum_{j=0}^\infty\frac{(n+1)!}{(j+n+1)!}\,u^j ,
\qquad T_n(0)=1 .
\]
For example $T_0(u)=(e^u-1)/u$. He and Qi \cite{HQ} put these functions and their derivatives in one family,
\begin{equation}\label{eq:S}
S_{m,n}(u)=\sum_{j=0}^\infty\frac1{\binom{j+m+n}{n}}\,\frac{u^j}{j!}\qquad(m,n\in\NN,\ u\in\RR).
\end{equation}
Then $S_{m,0}(u)=e^u$ and $S_{m,n+1}$ is the derivative of $T_n$ of order $m$ \cite[Theorem 5]{HQ}.

A function $F$ is \emph{absolutely monotonic} on an interval if $F^{(k)}\ge0$ there for all $k\in\NN$. On $[0,\infty)$ a
power series that converges everywhere has this property if and only if its coefficients are nonnegative. On the whole
line the property is much stronger: $u^2$ is absolutely monotonic on $[0,\infty)$ but not on $\RR$. By a theorem of
Bernstein \cite[Chapter IV]{W} absolute monotonicity on $\RR$ means that $F(u)=\int_{[0,\infty)}e^{ux}\,d\mu(x)$ with a
nonnegative measure $\mu$. We use only the easy direction of this theorem.

\subsection{The question}
For pairs in $\NN^2$ we write $s\succ t$ if $s$ \emph{strictly majorizes} $t$: the two sums are equal and the larger
entry of $s$ is larger than both entries of $t$. Products do not change when the two indices are exchanged, so we always
take
\begin{equation}\label{eq:order}
s_1>t_1\ge t_2>s_2\ge0,\qquad s_1+s_2=t_1+t_2 .
\end{equation}
Consider, for $m,n\in\NN$, integers $k,\ell\ge1$ and real constants $A$ and $B$,
\begin{align*}
G_{m,n;k,\ell}&=S_{m,n+\ell}\,S_{m+k,n}-S_{m,n}\,S_{m+k,n+\ell}, &
H_{n;s,t}&=S_{s_1,n+1}\,S_{s_2,n+1}-S_{t_1,n+1}\,S_{t_2,n+1},\\
J_{m;s,t}&=S_{m,t_1}\,S_{m,t_2}-A\,S_{m,s_1}\,S_{m,s_2}, &
K_{m;s,t}&=S_{m,s_1}\,S_{m,s_2}-B\,S_{m,t_1}\,S_{m,t_2}.
\end{align*}
Problem 3 of He and Qi \cite[Section 5]{HQ} says that $G_{m,n;k,\ell}$ and $H_{n;s,t}$ are absolutely monotonic on
$\RR$, and asks for the best constants $0<A<1$ and $0<B<1$, depending on $m$, $s$ and $t$, for which $J_{m;s,t}$ and
$K_{m;s,t}$ are absolutely monotonic on $\RR$. It is repeated as the Eighth Problem in Section 12.7.2.8 of the survey
\cite{QS}. Smallest cases are
\begin{align*}
G_n&=S_{0,n+1}S_{1,n}-S_{1,n+1}S_{0,n}, & H_n&=S_{2,n+1}S_{0,n+1}-S_{1,n+1}^2,\\
J_n&=S_{1,n+1}^2-\tfrac{n+1}{n+2}\,S_{1,n+2}S_{1,n}, & K_n&=\tfrac{n+1}{n+2}\,S_{1,n+2}S_{1,n}-\tfrac n{n+1}\,S_{1,n+1}^2 .
\end{align*}
That $G_n$ and $H_n$ are absolutely monotonic on $\RR$ was guessed by Qi \cite[Remark 7]{Q}, see also Zhang and Qi
\cite[Remark 3]{ZQ}; for $J_n$ it was guessed in \cite{HQ}. The three guesses are the Fifth Conjecture in Section
12.7.1.5 of \cite{QS}. Theorem 7 of \cite{HQ} states that $G_n$, $H_n$, $J_n$ for $n\ge0$ and $K_n$ for $n\ge1$ are
positive.

\subsection{Results}

\begin{theorem}\label{thm:GH}
For all $m,n\in\NN$ and all integers $k,\ell\ge1$ the function $G_{m,n;k,\ell}$ is absolutely monotonic on $\RR$. For all
$n\in\NN$ and all $s\succ t$ in $\NN^2$ the function $H_{n;s,t}$ is absolutely monotonic on $\RR$.
\end{theorem}

\begin{theorem}\label{thm:JK}
Let $m\in\NN$, let $s$ and $t$ be as in \eqref{eq:order}, and put
\[
A^*=\frac{t_1!\,t_2!}{s_1!\,s_2!},\qquad B^*=\frac{s_1s_2}{t_1t_2}.
\]
\begin{enumerate}
\item[(a)] The following are equivalent: $J_{m;s,t}$ is absolutely monotonic on $\RR$; $J_{m;s,t}(u)\ge0$ for all
$u>0$; $A\le A^*$.
\item[(b)] The following are equivalent: $K_{m;s,t}$ is absolutely monotonic on $\RR$; $K_{m;s,t}(u)\ge0$ for all
$u<0$; $B\le B^*$.
\end{enumerate}
We have $0<A^*<1$ and $0\le B^*<1$, and $B^*=0$ if and only if $s_2=0$.
\end{theorem}

So the best constants are $A^*$ and $B^*$, and they do not depend on $m$. The problem expects a constant
$0<B<1$ for every pair. If $s_2=0$, there is none: then $K_{m;s,t}$ is negative far to the left for every $B>0$.

\begin{corollary}\label{cor}
\begin{enumerate}
\item[(a)] $G_n$, $H_n$, $J_n$ and $K_n$ are absolutely monotonic on $\RR$ for all $n\in\NN$.
\item[(b)] For $s_2\ge1$ and all $u\in\RR$
\[
\frac{t_1!\,t_2!}{s_1!\,s_2!}\;S_{m,s_1}(u)S_{m,s_2}(u)\;\le\;S_{m,t_1}(u)S_{m,t_2}(u)\;\le\;
\frac{t_1t_2}{s_1s_2}\;S_{m,s_1}(u)S_{m,s_2}(u),
\]
and neither constant can be improved. The left inequality also holds for $s_2=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $s=(n+2,n)$ and $t=(n+1,n+1)$ we have $A^*=\frac{n+1}{n+2}$ and $B^*=\frac{n(n+2)}{(n+1)^2}$. So $J_n$ is
$J_{1;s,t}$ with $A=A^*$, and $K_n$ is $\frac{n+1}{n+2}K_{1;s,t}$ with $B=B^*$. Moreover $G_n=G_{0,n;1,1}$ and
$H_n=H_{n;(2,0),(1,1)}$. This gives (a), and (b) is a part of Theorem \ref{thm:JK}.
\end{proof}

For $m=1$, $s=(n+2,n)$ and $t=(n+1,n+1)$ the inequalities in (b) are those of \cite[Theorem 7]{HQ}. So the constants there
are best possible.

\subsection{An example}
Take $m=0$, $s=(2,0)$ and $t=(1,1)$. Here $S_{0,1}=(e^u-1)/u$, $S_{0,2}=2(e^u-1-u)/u^2$, $S_{0,0}=e^u$ and
$A^*=\frac12$. With this constant
\[
J=\frac{(e^u-1)^2-e^u(e^u-1-u)}{u^2}=\frac{1-e^u+u\,e^u}{u^2}=\int_0^1x\,e^{ux}\,dx ,
\]
and the integral shows at once that all derivatives are positive on $\RR$. The proof below finds such an integral in all
cases.

\subsection{What was known}\label{sec:known}
Comparison of coefficients in \eqref{eq:S} gives
\begin{equation}\label{eq:kummer}
S_{m,n}(u)=\frac{m!\,n!}{(m+n)!}\;{}_1F_1(m+1;m+n+1;u),
\end{equation}
where ${}_1F_1$ is Kummer's confluent hypergeometric function. The papers \cite{HQ} and \cite{QS} do not mention
this, but for Kummer's function several parts of the theorems are known. The numbers of theorems and remarks in \cite{BI},
\cite{KK1} and \cite{KK2} are those of the arXiv versions.
\begin{itemize}
\item \emph{$H_{n;s,t}$ on the positive half-line.} Theorem 3 of Kalmykov and Karp \cite{KK2} treats the series with the
terms $g_j\,\Gamma(a+j+\mu)\,x^j/(\Gamma(c+j+\mu)\,j!)$, $c\ge a>0$, $g_j\ge0$. For $g_j=1$, $a=s_2+1$ and $c=s_2+n+2$ it
says that the Maclaurin coefficients of $H_{n;s,t}$ are nonnegative.
\item \emph{$J_{m;s,t}$ with $A\le A^*$ on the positive half-line.} Theorem 2 of Kalmykov and Karp \cite{KK1} treats the
series with the terms $g_jx^j/\Gamma(\mu+j)$ for log-concave $g_j$. Since $S_{m,n}/n!$ is such a series with $\mu=m+n+1$
and $g_j=(j+m)!/j!$, it gives nonnegative Maclaurin coefficients of $J_{m;s,t}$ for $A=A^*$.
\item \emph{$K_{m;s,t}$ and $H_{n;s,t}$ for neighbours.} For $s=(r+1,r-1)$ and $t=(r,r)$, $r\ge2$, the function
$K_{m;s,t}$ with $B=B^*$ is, up to a positive factor, a determinant of order two of a kind studied by Ismail and Laforgia
\cite{IL}. Baricz and Ismail \cite[Remark 9]{BI} quote their Theorem 2.7, by which it is absolutely monotonic on
$(0,\infty)$, and give a new proof by an explicit integral. A second determinant there is, up to a factor, $H_{n;s,t}$ for
$s=(r+1,r-1)$ and $t=(r,r)$, $r\ge1$. Both integrals have the form $\int e^{ux}\,d\mu(x)$ with a nonnegative measure on a
bounded interval. They stay valid for all real $u$, and so they give absolute monotonicity on $\RR$, although only
$(0,\infty)$ is mentioned. In substance this contains the statements on $H_n$ and $K_n$ in Corollary \ref{cor}(a).
\end{itemize}
Related results on shifts of one parameter are in Karp and Sitnik \cite{KS}. We did not find in the literature: the
statement on $G$; absolute monotonicity on all of $\RR$ of $J$, and of $H$ and $K$ for general $s$ and $t$; and the
necessity of $A\le A^*$ and $B\le B^*$. The proofs for $G$, $H$ and $K$ are short symmetrizations, in the same spirit as
the integrals in \cite{BI}. For $J$ this is not enough, and Lemma \ref{lem:step} is the main step of the paper.

\section{Tools}

The beta integral gives $1/\binom{j+m+n}{n}=n\int_0^1y^{n-1}(1-y)^{j+m}\,dy$ for $n\ge1$. We multiply by $u^j/j!$ and sum
over $j$:
\begin{equation}\label{eq:int}
S_{m,n}(u)=n\int_0^1y^{n-1}(1-y)^m\,e^{u(1-y)}\,dy\qquad(n\ge1).
\end{equation}
This is Theorem 5 of \cite{HQ}.

\begin{lemma}\label{lem:sym}
Let $g$ be bounded and measurable on $[0,1]^2$ with $g(x,y)+g(y,x)\ge0$ for all $x,y$. Then
$F(u)=\int_0^1\!\int_0^1g(x,y)\,e^{u(2-x-y)}\,dx\,dy$ is absolutely monotonic on $\RR$.
\end{lemma}

\begin{proof}
We may differentiate under the integral, and we may exchange the names of $x$ and $y$. So $F^{(k)}(u)$ is the integral of
$\frac12\bigl(g(x,y)+g(y,x)\bigr)(2-x-y)^k\,e^{u(2-x-y)}\ge0$.
\end{proof}

\begin{lemma}\label{lem:muir}
Let $s$ and $t$ be as in \eqref{eq:order}, $c=t_2-s_2$ and $d=t_1-s_2$. For $p,q\ge0$
\[
p^{s_1}q^{s_2}+p^{s_2}q^{s_1}-p^{t_1}q^{t_2}-p^{t_2}q^{t_1}=(pq)^{s_2}\,(p^c-q^c)(p^d-q^d)\ge0 .
\]
\end{lemma}

\begin{proof}
Expand the right side and use $s_1=s_2+c+d$. Since $c,d\ge1$, both differences have the sign of $p-q$.
\end{proof}

This is Muirhead's inequality for two variables.

\begin{lemma}\label{lem:lim}
Let $m,n\in\NN$. Then
\[
\lim_{u\to\infty}u^n e^{-u}S_{m,n}(u)=n!\qquad\text{and}\qquad \lim_{v\to\infty}v^{m+1}S_{m,n}(-v)=n\,m!\,.
\]
\end{lemma}

\begin{proof}
For $n=0$ we have $S_{m,0}(u)=e^u$, and the limits are $1$ and $0$. Let $n\ge1$. In \eqref{eq:int} we substitute $y=z/u$ for
the first limit, and $y=1-z/v$ for the second one:
\[
u^ne^{-u}S_{m,n}(u)=n\int_0^uz^{n-1}\Bigl(1-\frac zu\Bigr)^me^{-z}\,dz,\qquad
v^{m+1}S_{m,n}(-v)=n\int_0^v\Bigl(1-\frac zv\Bigr)^{n-1}z^me^{-z}\,dz .
\]
By dominated convergence the right sides tend to $n\,(n-1)!$ and $n\,m!$.
\end{proof}

\section{Proof of Theorem \ref{thm:GH}}

\emph{The function $G$.} Let $n\ge1$. We use \eqref{eq:int} with the variable $x$ for the factors with first index $m$ and
with $y$ for the factors with first index $m+k$. Then $G_{m,n;k,\ell}$ has the form of Lemma \ref{lem:sym} with
\[
g(x,y)=n(n+\ell)\,(xy)^{n-1}\bigl((1-x)(1-y)\bigr)^m\,(1-y)^k\,(x^\ell-y^\ell),
\]
and
\[
g(x,y)+g(y,x)=n(n+\ell)\,(xy)^{n-1}\bigl((1-x)(1-y)\bigr)^m\,(x^\ell-y^\ell)\bigl((1-y)^k-(1-x)^k\bigr)\ge0,
\]
because both differences have the sign of $x-y$. For $n=0$ we have
\[
G_{m,0;k,\ell}(u)=e^u\bigl(S_{m,\ell}(u)-S_{m+k,\ell}(u)\bigr)
=\ell\int_0^1y^{\ell-1}(1-y)^m\bigl(1-(1-y)^k\bigr)\,e^{u(2-y)}\,dy ,
\]
and every derivative of this integral is nonnegative.

\emph{The function $H$.} By \eqref{eq:int}, $H_{n;s,t}$ has the form of Lemma \ref{lem:sym} with
\[
g(x,y)=(n+1)^2(xy)^n\bigl(p^{s_1}q^{s_2}-p^{t_1}q^{t_2}\bigr),\qquad p=1-x,\quad q=1-y,
\]
and $g(x,y)+g(y,x)\ge0$ by Lemma \ref{lem:muir}. \qed

\section{Proof of Theorem \ref{thm:JK}}

\subsection{The constants}
From \eqref{eq:order} we get $t_1t_2-s_1s_2=(t_1-s_2)(t_2-s_2)>0$, since $s_1=t_1+t_2-s_2$. So $0\le B^*<1$, and $B^*=0$ only for
$s_2=0$. With $i=s_1-t_1=t_2-s_2\ge1$, $A^*$ is the product of the $i$ numbers $(s_2+j)/(t_1+j)$, $1\le j\le i$, and each of
them is less than $1$.

\subsection{Necessity}
By Lemma \ref{lem:lim}, with $N=s_1+s_2=t_1+t_2$,
\begin{align*}
\lim_{u\to\infty}u^Ne^{-2u}J_{m;s,t}(u)&=t_1!\,t_2!-A\,s_1!\,s_2!\,,\\
\lim_{v\to\infty}v^{2m+2}K_{m;s,t}(-v)&=(m!)^2\,(s_1s_2-B\,t_1t_2).
\end{align*}
If $A>A^*$, the first limit is negative, and $J_{m;s,t}(u)<0$ for all large $u$. If $B>B^*$, the second limit is negative, and
$K_{m;s,t}(-v)<0$ for all large $v$. An absolutely monotonic function is nonnegative. So in both parts of the theorem the
first condition implies the second one, and the second one implies the third one. It remains to show that the third
condition implies the first one.

\subsection{Sufficiency in part (b)}
First let $B=B^*$. If $s_2=0$, then $B^*=0$, and $K_{m;s,t}=S_{m,s_1}S_{m,s_2}$ is absolutely monotonic as a product of two
absolutely monotonic functions. If $s_2\ge1$, all four indices are positive, and by \eqref{eq:int} the function $K_{m;s,t}$
has the form of Lemma \ref{lem:sym} with
\[
g(x,y)=s_1s_2\,\bigl((1-x)(1-y)\bigr)^m\bigl(x^{s_1-1}y^{s_2-1}-x^{t_1-1}y^{t_2-1}\bigr).
\]
Lemma \ref{lem:muir} for the exponents $s_1-1$, $s_2-1$, $t_1-1$, $t_2-1$ shows $g(x,y)+g(y,x)\ge0$. If $B<B^*$, we add the
absolutely monotonic function $(B^*-B)\,S_{m,t_1}S_{m,t_2}$.

\subsection{Sufficiency in part (a)}
Here symmetrization does not help, because the factorials do not fit to the integrand. We compare the two products on each
line $x+y=e$.

For $0<e<2$ and integers $a,b\ge1$ let
\begin{equation}\label{eq:phi}
\varphi_{a,b}(e)=\int\frac{x^{a-1}}{(a-1)!}\,\frac{y^{b-1}}{(b-1)!}\,\bigl((1-x)(1-y)\bigr)^m\,dx,\qquad y=e-x,
\end{equation}
over all $x$ with $0\le x\le1$ and $0\le e-x\le1$. For $a\ge1$ let
\[
\varphi_{a,0}(e)=\frac{e^{a-1}}{(a-1)!}(1-e)^m\ \text{ if }e\le1,\qquad \varphi_{a,0}(e)=0\ \text{ if }e>1 .
\]
Then for $a\ge1$ and $b\ge0$
\begin{equation}\label{eq:dens}
S_{m,a}(u)\,S_{m,b}(u)=a!\,b!\int_0^2\varphi_{a,b}(e)\,e^{u(2-e)}\,de .
\end{equation}
For $b\ge1$ this is the product of two integrals \eqref{eq:int} after the substitution $e=x+y$, and for $b=0$ it is
\eqref{eq:int} times $e^u$.

\begin{lemma}\label{lem:step}
Let $a\ge b\ge1$ be integers and $0<e<2$. Then $\varphi_{a,b}(e)\ge\varphi_{a+1,b-1}(e)$.
\end{lemma}

\begin{proof}
Put $x=\frac e2+r$, $y=\frac e2-r$ and $h=1-\frac e2$. The conditions $0\le x,y\le1$ mean $|r|\le T$ with $T=\min(\frac e2,h)$.
Moreover $(1-x)(1-y)=h^2-r^2$. Let
\[
w(r)=(h^2-r^2)^m,\qquad P(r)=\frac{x^a}{a!}\,\frac{y^{b-1}}{(b-1)!} .
\]

\emph{Integration by parts.} Since $\frac{dx}{dr}=1$ and $\frac{dy}{dr}=-1$, for $b\ge2$
\[
P'(r)=\frac{x^{a-1}}{(a-1)!}\,\frac{y^{b-1}}{(b-1)!}-\frac{x^a}{a!}\,\frac{y^{b-2}}{(b-2)!} ,
\]
and for $b=1$ the second term is missing. Hence $\int_{-T}^Tw\,P'\,dr$ is $\varphi_{a,b}(e)-\varphi_{a+1,b-1}(e)$ for
$b\ge2$, and it is $\varphi_{a,1}(e)$ for $b=1$. On the other hand
\begin{equation}\label{eq:parts}
\int_{-T}^Tw\,P'\,dr=w(T)P(T)-w(-T)P(-T)-\int_{-T}^Tw'\,P\,dr .
\end{equation}

\emph{The last integral.} For $m=0$ it is zero. For $m\ge1$ we have $-w'(r)=2mr(h^2-r^2)^{m-1}$, which is an odd function of
$r$. The change from $r$ to $-r$ exchanges $x$ and $y$. So
\[
-\int_{-T}^Tw'\,P\,dr=\int_0^T2mr(h^2-r^2)^{m-1}\,\frac{(xy)^{b-1}\bigl(x^{a-b+1}-y^{a-b+1}\bigr)}{a!\,(b-1)!}\,dr\ge0,
\]
because $x\ge y\ge0$ for $r\ge0$ and $a-b+1\ge1$.

\emph{The boundary terms for $b\ge2$.} If $e\le1$, then $T=\frac e2$. At $r=T$ we have $y=0$, at $r=-T$ we have $x=0$, and
$P(T)=P(-T)=0$. If $e>1$, then $T=h$. For $m\ge1$ we have $w(T)=w(-T)=0$. For $m=0$ we have $w=1$, and $(x,y)$ is $(1,e-1)$ at
$r=T$ and $(e-1,1)$ at $r=-T$, so that
\[
P(T)-P(-T)=\frac{(e-1)^{b-1}-(e-1)^a}{a!\,(b-1)!}\ge0,
\]
since $0<e-1<1$ and $b-1<a$. So the right side of \eqref{eq:parts} is nonnegative, and this is the claim for $b\ge2$.

\emph{The boundary terms for $b=1$.} Here $P=x^a/a!$. If $e\le1$, then $x=e$, $y=0$ and $w=(1-e)^m$ at $r=T$, and $P(-T)=0$. So
the boundary terms are $(1-e)^me^a/a!=\varphi_{a+1,0}(e)$, and \eqref{eq:parts} gives
$\varphi_{a,1}(e)\ge\varphi_{a+1,0}(e)$. If $e>1$, then $\varphi_{a+1,0}(e)=0\le\varphi_{a,1}(e)$.
\end{proof}

Now let $s$ and $t$ be as in \eqref{eq:order}. We go from $s$ to $t$ through the pairs $(s_1-i,s_2+i)$,
$0\le i\le s_1-t_1$. Every pair $(a,b)$ after the first one satisfies $a\ge t_1\ge t_2\ge b\ge1$, and the pair before it is
$(a+1,b-1)$. By Lemma \ref{lem:step} the value of $\varphi$ does not decrease in any step, and so
\begin{equation}\label{eq:chain}
\varphi_{t_1,t_2}(e)\ge\varphi_{s_1,s_2}(e)\qquad(0<e<2).
\end{equation}
By \eqref{eq:dens} and the definition of $A^*$, for $A=A^*$
\[
J_{m;s,t}(u)=t_1!\,t_2!\int_0^2\bigl(\varphi_{t_1,t_2}(e)-\varphi_{s_1,s_2}(e)\bigr)\,e^{u(2-e)}\,de ,
\]
and by \eqref{eq:chain} all derivatives are nonnegative on $\RR$. If $A<A^*$, we add the absolutely monotonic function
$(A^*-A)\,S_{m,s_1}S_{m,s_2}$. \qed

\subsection*{Programs}
The proofs do not use a computer. Two programs test the statements in small cases. The program \file{verify.py} calculates
with fractions. It compares the first seven Maclaurin coefficients of both sides of \eqref{eq:dens} for $m\le3$ and
$0\le b\le a\le5$, $a\ge1$; it checks \eqref{eq:chain}, and the corresponding inequality with $B^*$ between the densities of
$S_{m,s_1}S_{m,s_2}$ and $S_{m,t_1}S_{m,t_2}$, at $399$ values of $e$ for $m\le4$ and $s_1\le9$; and in a few cases it shows a
negative Maclaurin coefficient of $J_{m;s,t}$ for $A=1.01A^*$ and a negative value of $K_{m;s,t}$ for $B=1.01B^*$. The
program \file{second\_check.py} shares no code with it. It uses only the series \eqref{eq:S}, the rule
$S_{m,n}'=S_{m+1,n}$ and the product rule, with $400$ digits. It tests the signs of the derivatives of order $0$ to $8$ of
$G$, $H$, $J$ with $A=A^*$ and $K$ with $B=B^*$ at six points between $-80$ and $8$ for small indices, and the signs of $J$ at
$300$ and of $K$ at $-300$ for constants that are slightly too large.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}